\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,left=28mm,right=28mm,top=25.5mm,bottom=26mm,headheight=15pt,headsep=6mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,microtype,fancyhdr,xcolor}
\definecolor{link}{RGB}{20,70,105}
\usepackage[colorlinks=true,allcolors=link,bookmarksnumbered=true]{hyperref}
\hypersetup{
  pdftitle={Evasiveness of Monotone Graph Properties Determined by the Degree Sequence},
  pdfauthor={Luca Pezzullo},
  pdfsubject={Deterministic decision trees for graph properties},
  pdfkeywords={Evasiveness, degree sequence, Cayley graphs, fixed points, simplicial homology},
  pdflang={en}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\Q}{\mathbb Q}
\newcommand{\HH}{\widetilde H}
\newcommand{\La}{\Lambda_n}
\newcommand{\cay}{\operatorname{Cay}}
\newcommand{\orb}{\mathcal O}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\coeff}{[z^{c-1}]}
\title{Evasiveness of Monotone Graph Properties Determined by the Degree Sequence}
\author{Luca Pezzullo}
\date{January 2, 2027}
\begin{document}
\thispagestyle{empty}
\begin{center}
  {\LARGE\bfseries Evasiveness of Monotone Graph Properties\\[3pt]
  Determined by the Degree Sequence\par}
  \vspace{10pt}
  {\large Luca Pezzullo\par}
  \vspace{2pt}
  University of Padova, Italy\\
  \href{mailto:luca.pezzullo@unipd.it}{\texttt{luca.pezzullo@unipd.it}}\\[3pt]
  January 2, 2027
\end{center}
\begingroup\small
\noindent\emph{Preface on the use of AI.}
This work was developed with extensive use of OpenAI ChatGPT (Sol 5.6, Sol 6.2, Astra 6.2 and Astra 6.3). The models contributed to the mathematical constructions, the development and internal checking of the proofs, the literature search, the design, implementation and execution of computer checks, and the drafting, translation and revision of the manuscript.
\par\medskip
\noindent\textbf{Abstract.}
Every nonconstant monotone graph property determined by the degree sequence is evasive. This answers a question of Buss and Buss. It suffices that the property agree on equal-degree Cayley graphs of one prescribed abelian group of each order. Monotonicity then gives a degree threshold on these graphs. For degree-sequence properties the signed count for a full cycle vanishes when the order and threshold are both even. We obtain a nonzero count using either translations of a group with three involutions or a cyclic permutation of blocks with a field multiplier on the last block. In the latter case the count is nonzero exactly when the block size does not divide the threshold. The proof also gives nonvanishing reduced homology of the complex of rejected graphs over explicit coefficient fields.
\par\endgroup

\section{Introduction}\label{sec:intro}

Let $V$ be a set of $n\ge 2$ vertices and $E=\binom V2$. We identify each simple graph on $V$ with its edge set. A graph property is a function $f:2^E\to\{0,1\}$ invariant under permutations of $V$. Throughout, $f$ is nonconstant and monotone, with the convention that adding edges preserves acceptance. A deterministic decision tree asks whether individual pairs are edges. Write $D(f)$ for the minimum worst-case number of queries needed to compute $f$ exactly. The property is \emph{evasive} if $D(f)=\binom n2$.

The Aanderaa--Karp--Rosenberg conjecture predicts evasiveness for every such $f$. Buss and Buss \cite[Theorem~1.1]{BB} proved it for the property of having at least $k$ vertices of degree at least $d$, for all nontrivial choices of the parameters. Immediately after Proposition~5.1 they ask whether evasiveness holds for every monotone property determined by the degree sequence. We prove that it does.

\begin{theorem}\label{th:deg}
Every nonconstant monotone graph property that depends only on the multiset of vertex degrees is evasive.
\end{theorem}

We will use much less information about $f$. Write $\Z_s$ for the additive group of residues modulo $s$, and set
\begin{equation}\label{eq:group}
\La=\begin{cases}
\Z_n,&4\nmid n,\\
\Z_{n/2}\times\Z_2,&4\mid n.
\end{cases}
\end{equation}
For $S=-S\subseteq\La\setminus\{0\}$, the Cayley graph $\cay(\La,S)$ joins $u$ and $v$ when $v-u\in S$. It is regular of degree $|S|$. We evaluate $f$ on this graph using any identification of $\La$ with $V$.

\begin{theorem}\label{th:cayley}
Suppose that, for all inverse-closed $S,T\subseteq\La\setminus\{0\}$,
\begin{equation}\label{eq:agree}
 |S|=|T|\quad\Longrightarrow\quad
 f\bigl(\cay(\La,S)\bigr)=f\bigl(\cay(\La,T)\bigr).
\end{equation}
Then $f$ is evasive.
\end{theorem}

Theorem~\ref{th:deg} follows at once, since regular graphs of the same degree have the same degree sequence. In particular, any counterexample to the conjecture must, by Theorem~\ref{th:cayley}, distinguish two equal-degree Cayley graphs on the group~\eqref{eq:group}. We call Cayley graphs on a cyclic group \emph{circulants}.

\begin{example}\label{ex:petersen}
On ten vertices, accept a graph if it has minimum degree at least four or contains the Petersen graph as a subgraph. This property satisfies~\eqref{eq:agree} but takes both values on cubic graphs. Indeed, a cubic graph on ten vertices containing the Petersen graph must equal it up to isomorphism. Every cubic circulant on $\Z_{10}$ has steps $5,\pm a$ and contains the $4$-cycle $0,a,a+5,5,0$. The Petersen graph has no such cycle. In its representation by disjointness of two-element subsets of a five-element set, any two distinct vertices have at most one common neighbor. Thus the circulants are accepted exactly from degree four onwards, whereas the Petersen graph is accepted at degree three.
\end{example}

\paragraph{Strategy and related work.}
Buss and Buss \cite[Lemma~3.1 and Proposition~5.1]{BB} evaluate a signed count for an $n$-cycle. For degree-sequence properties the count vanishes precisely when $n$ and the least accepted regular degree $c$ are both even. Their second permutation for the $k,d$ problem can yield different degrees on its two vertex orbits. Knowing $c$ alone then need not determine the answer. For their particular family, Buss and Buss also prove rational homology nonvanishing and give lower bounds on the number of inputs requiring all queries.

We keep the action transitive on vertices. First we show that a threshold exists even under~\eqref{eq:agree}. We then apply the topological method of Kahn, Saks and Sturtevant \cite{KSS}, as presented by Miller \cite{Mil}. When $4\mid n$, three involutions in $\La$ suffice to prevent cancellation. When $n$ is twice an odd number, we choose a prime power from the factorization of $n$ according to $c$. The corresponding action has many edge orbits, but every union of them is a circulant. This gives a signed count determined entirely by $c$.

\section{A threshold on one family of Cayley graphs}\label{sec:cutoff}

The usual nested regular graphs obtained from a one-factorization need not belong to our prescribed family. It suffices to compare one pair of graphs at each step, and the vertex labels may change from one comparison to the next.

\begin{lemma}\label{lem:threshold}
Assume~\eqref{eq:agree}. The degrees realized on $\La$ are the even integers in $[0,n-1]$ for odd $n$, and all the integers in that interval for even $n$. There is a unique realized degree $c$, with $1\le c\le n-1$, such that
\[
 f\bigl(\cay(\La,S)\bigr)=1\quad\Longleftrightarrow\quad |S|\ge c .
\]
\end{lemma}

\begin{proof}
For odd $n$, successively add the inverse pairs of nonzero elements of $\Z_n$. For $4\mid n$, the group $\La$ has three involutions. Reserve one of them. The other two singletons and the $n/2-2$ inverse pairs of size two realize every size from $0$ to $n-2$. Adding the reserved element thus gives each required comparison.

Suppose $n=2m$ with $m$ odd. The unique involution in $\Z_{2m}$ gives every comparison from an even degree to the next odd degree. This settles $n=2$. For $m\ge3$ identify $\Z_{2m}$ with $\Z_m\times\Z_2$. We need to compare degrees $2a+1$ and $2a+2$ for $0\le a\le m-2$.

First let $0\le a\le (m-3)/2$. In each of the two layers take the circulant with steps $\pm1,\ldots,\pm a$, with no steps if $a=0$. Let $H$ be their disjoint union. For $d\in\Z_m$ put
\[
 M_d=\bigl\{\{(i,0),(i+d,1)\}:i\in\Z_m\bigr\}.
\]
Writing $+$ for edge union, we have
\begin{equation}\label{eq:matches}
 H+M_0\ \subsetneq\ H+M_0+M_2\ \cong\ H+M_{-1}+M_1 .
\end{equation}
The isomorphism translates the second layer by $-1$ and fixes the first. The two outer graphs are Cayley graphs, with cross-layer steps $(0,1)$ on the left and $(\pm1,1)$ on the right. Since $m\ge3$, the matchings in the middle are disjoint. The degrees at the two ends are $2a+1$ and $2a+2$.

For $(m-1)/2\le a\le m-2$ apply~\eqref{eq:matches} with $a'=m-a-2$, which lies in $[0,(m-3)/2]$. Taking complements reverses the inclusion and gives degrees $2a+1$ and $2a+2$ in increasing order. Complements of Cayley graphs on $\La$ are again Cayley graphs on $\La$.

Thus monotonicity and isomorphism invariance give a nondecreasing function of the realized degree by~\eqref{eq:agree}. The empty graph is rejected and the complete graph is accepted, so the first accepted degree is the required $c$.
\end{proof}

\section{An integer obstruction from fixed points}\label{sec:trace}

Write $\Delta=\{G\subseteq E:f(G)=0\}$ for the simplicial complex of rejected graphs, including the empty face. We use augmented chains, so that $\HH_{-1}(\{\varnothing\};K)=K$ for a field $K$. Write $\HH_*(\Delta;K)\ne0$ if some reduced homology group is nonzero. If $\Delta=\{\varnothing\}$, a tree must query every pair on the empty graph to distinguish it from each one-edge graph. Otherwise non-evasiveness implies that $\Delta$ is collapsible \cite{KSS}, hence acyclic over every field. See also \cite[Theorem~2.1]{Mil}.

For a group $\Gamma$ of permutations of $V$, let $\orb_\Gamma$ be its orbits on $E$. Define
\begin{equation}\label{eq:sum}
 L_\Gamma=\sum_{J\subseteq\orb_\Gamma}(-1)^{|J|}
 \ind\biggl\{\bigcup_{O\in J}O\in\Delta\biggr\}.
\end{equation}
The sign counts selected orbits. This sum is one minus the Euler characteristic of the complex of allowed orbit sets. We recall the argument behind the fixed-point criterion \cite[Theorem~4.11]{Mil} to specify the coefficient field and explain why~\eqref{eq:sum} is evaluated over the integers.

\begin{lemma}\label{lem:integer}
If $\Gamma$ is cyclic and $\Delta$ is $\Q$-acyclic, then $L_\Gamma=0$. If $\Gamma$ has a normal $p$-subgroup $N$ with cyclic quotient and $\Delta$ is $\F_p$-acyclic, then $L_\Gamma=0$ as an integer.
\end{lemma}

\begin{proof}
For the second assertion let $K$ be the complex on $N$-orbits of edges whose faces are the sets of orbits with union in $\Delta$. An orbit that is never allowed contributes no vertex. The realization $|K|$ identifies with $|\Delta|^N$ by distributing the weight of each orbit equally among its edges. Indeed, fixed points have constant barycentric coordinates on each orbit.

Smith theory gives $\F_p$-acyclicity of $|K|$. To apply the simplicial version \cite[Proposition~4.4 and Corollary~4.5]{Mil}, pass to the first barycentric subdivision of $\Delta$. A simplex there is a chain of faces, so each element stabilizing it fixes every vertex of the chain. The fixed subcomplex therefore realizes the entire fixed set. It follows that $K$ is also $\Q$-acyclic, since the rank of each integral boundary matrix over $\Q$ is at least its rank over $\F_p$. If $N$ is trivial, this rank comparison applies directly to $\Delta$. For the first assertion take $N=1$ and $K=\Delta$ from the outset.

A generator of $\Gamma/N$ acts on $K$. Its alternating trace on the augmented chain complex over $\Q$ is zero by acyclicity. Indeed, the trace on each chain group is the sum of the traces on the boundary spaces in that degree and the preceding one, so these cancel in pairs. Only setwise invariant faces contribute. An invariant face with $k$ vertices and $j$ cycles of the generator has orientation sign $(-1)^{k-j}$. Its contribution, including the chain degree sign, is
\[
 (-1)^{k-1}(-1)^{k-j}=-(-1)^j .
\]
This includes the empty face in degree $-1$. The cycles on $N$-orbits correspond exactly to $\Gamma$-orbits of edges. Hence the trace sum equals $-L_\Gamma$, proving both assertions.
\end{proof}

Suppose now that $\Gamma$ is vertex-transitive and every union of its edge orbits is accepted exactly when its degree is at least $c$. If the individual orbit graphs have degrees $d_1,\ldots,d_s$, these degrees add under disjoint edge union. Expanding the product and summing the coefficients of degrees less than $c$ gives
\begin{equation}\label{eq:product}
 L_\Gamma=\coeff\frac{\prod_{i=1}^{s}(1-z^{d_i})}{1-z}.
\end{equation}
Here $[z^a]$ denotes coefficient extraction.

\section{Translation groups}\label{sec:trans}

Assume~\eqref{eq:agree} and let $\Gamma$ be the translation group of $\La$. Its edge orbits are indexed by nonzero differences up to sign. Their degrees are one for involutions and two otherwise. The orbit unions are exactly the graphs in~\eqref{eq:agree}, so Lemma~\ref{lem:threshold} supplies the threshold $c$.

\paragraph{Odd order.}
Put $m=(n-1)/2$ and $c=2j+2$, where $0\le j\le m-1$. The numerator in~\eqref{eq:product} is $(1-z^2)^m$. Thus
\[
 L_\Gamma=\sum_{i=0}^j(-1)^i\binom mi=(-1)^j\binom{m-1}{j}\ne0.
\]

\paragraph{Cyclic translations in even order.}
For $\Z_{2m}$ with threshold $c$ on circulants, the single involution cancels the denominator, leaving $(1-z^2)^{m-1}$. For $c=2j+1$ we get $L_\Gamma=(-1)^j\binom{m-1}{j}\ne0$ since $0\le j\le m-1$. For even $c$ the coefficient is zero. These cyclic computations follow Buss and Buss \cite[Lemma~3.1]{BB}. We use $\Z_{2m}$ here for odd $m$.

\paragraph{Three involutions.}
Suppose $4\mid n$ and set $t=n/2-2$, an even nonnegative integer. The second factor in $\Z_{n/2}\times\Z_2$ is a normal $2$-subgroup with cyclic quotient. The three involutions give
\begin{equation}\label{eq:three}
 L_\Gamma=\coeff(1-z)^2(1-z^2)^t
 =\begin{cases}
 -2(-1)^j\binom tj,& c=2j+2,\\[3pt]
 (-1)^j\left(\binom tj-\binom t{j-1}\right),& c=2j+1 .
 \end{cases}
\end{equation}
We set binomial coefficients outside the row equal to zero. For even $c$ we have $0\le j\le t$. For odd $c$ we have $0\le j\le t+1$. The two endpoint differences in the second line are $1$ and $-1$. Equality of the two interior coefficients would require $2j=t+1$, impossible for even $t$. This covers $n=4$ as well.

By Lemma~\ref{lem:integer} we obtain nonzero reduced homology over $\Q$ in the two nonvanishing cyclic cases and over $\F_2$ for $4\mid n$. It remains to treat $n=2m$ with $m$ odd and $c$ even.

\section{Choosing the block size}\label{sec:blocks}

We use independent translations within blocks together with one permutation of the blocks. Related affine actions occur in Babai, Banerjee, Kulkarni and Naik \cite[p.~78]{BBKN}. Wu and Peng \cite[proof of Theorem~3, part~(2)]{WP} use the permutation below for two or three blocks, where all edges between blocks form one orbit. See also Roberts \cite{Rob} for two blocks. For an arbitrary even number of blocks we retain a separate orbit for each cyclic distance. This makes the vanishing of the sum a divisibility condition.

\newpage
\begin{proposition}\label{prop:blocks}
Let $n=bq$ with $b$ even and $q=p^a$ for an odd prime $p$ and $a\ge1$. Suppose that on the circulants of order $n$ the property $f$ accepts precisely those of degree at least $c$, where $1\le c<n$. Put $h=b/2-1$ and write $c=q\ell+r$, $0\le r<q$. There is a vertex-transitive group $\Gamma$ with a normal $p$-subgroup and cyclic quotient such that
\begin{equation}\label{eq:block}
 L_\Gamma=\begin{cases}
 0,&r=0,\\[2pt]
 (-1)^{\lceil\ell/2\rceil}\displaystyle\binom h{\lfloor\ell/2\rfloor},&1\le r<q .
 \end{cases}
\end{equation}
In particular, $q\nmid c$ implies $\HH_*(\Delta;\F_p)\ne0$.
\end{proposition}

\begin{proof}
Use vertices $(i,u)$ with $0\le i<b$ and $u\in\F_q$. Let $N=(\F_q,+)^b$ act by independent translations on the blocks. Fix a generator $\alpha$ of $\F_q^\times$ and set
\[
 \tau(i,u)=
 \begin{cases}
 (i+1,u),&i<b-1,\\
 (0,\alpha u),&i=b-1 .
 \end{cases}
\]
Then $\tau$ normalizes $N$, permuting the translation parameters and multiplying the last one by $\alpha$ as it moves to the first block. Thus $\Gamma=\langle N,\tau\rangle$ is transitive, $N$ is a normal $p$-subgroup and $\Gamma/N$ is cyclic. No coprimality assumption on $b$ and $q-1$ is needed.

Since $\tau^b$ multiplies by $\alpha$ in every block, the translations and powers of $\tau^b$ act transitively on ordered pairs of distinct points within a given block. The cycle on the blocks therefore puts all internal edges in one orbit of degree $q-1$. Between any two fixed distinct blocks, $N$ is transitive on the edges. Thus one orbit of degree $q$ joins opposite blocks, and each of the $h$ other positive cyclic distances gives an orbit of degree $2q$.

To see why the circulant hypothesis suffices, choose any bijection $\lambda:\F_q\to\{0,\ldots,q-1\}$. Label $(i,u)$ by $i+b\lambda(u)$ modulo $n$. For distinct vertices the edge orbit depends only on the difference of the labels modulo $b$, up to sign, with zero corresponding to internal edges. Translation by one modulo $n$ preserves each orbit. Hence every orbit union is a circulant, whether or not this translation belongs to $\Gamma$.

Formula~\eqref{eq:product} now reads
\begin{equation}\label{eq:bprod}
 L_\Gamma=\coeff (1+z+\cdots+z^{q-2})(1-z^q)(1-z^{2q})^h .
\end{equation}
If $r=0$, the required exponent is $-1$ modulo $q$, a residue missing from the first factor. Otherwise the first factor must supply $z^{r-1}$. The parity of $\ell$ selects $1$ or $-z^q$ from the second factor, leaving the term of index $\lfloor\ell/2\rfloor$ in the last one. This proves~\eqref{eq:block}. Since $0\le\ell\le b-1=2h+1$, the indicated binomial coefficient is positive. Lemma~\ref{lem:integer} gives the homology assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:cayley}]
Take the threshold $c$ of Lemma~\ref{lem:threshold}. In all cases covered by a nonzero translation sum in Section~\ref{sec:trans}, the complex $\Delta$ has nonzero reduced homology over the indicated field and hence $f$ is evasive.

It remains to consider $n=2m$ with $m$ odd and $c$ even. The only positive multiple of $m$ below $2m$ is odd, so $m\nmid c$. Choose any prime
\begin{equation}\label{eq:prime}
 p\ \bigm|\ \frac{m}{\gcd(m,c)}
 \qquad\text{and put}\qquad q=p^{v_p(m)},
\end{equation}
where $v_p(m)$ is the exponent of $p$ in $m$. Then $q\nmid c$ and $b=n/q$ is even. Here $\La=\Z_n$, so Lemma~\ref{lem:threshold} gives precisely the hypothesis on circulants in Proposition~\ref{prop:blocks}. The proposition yields $\HH_*(\Delta;\F_p)\ne0$ for every prime in~\eqref{eq:prime}. Again $\Delta$ cannot be collapsible, which proves evasiveness.
\end{proof}

\newpage
\begin{example}\label{ex:counts}
For $(n,c)=(18,6)$, block size $3$ gives zero, whereas size $9$ gives $1$. Thus using the full prime power can be essential. For $(n,c)=(42,14)$ and $q=3$ we have $h=6$ and $\ell=4$, so $L_\Gamma=\binom62=15$. This is zero modulo $3$. The integer equality in Lemma~\ref{lem:integer} is what detects nonvanishing over $\F_3$.
\end{example}

\section{Coefficient fields for regular graphs}\label{sec:fields}

If agreement extends to all regular graphs, then for $4\mid n$ we may use the translations of both $\Z_n$ and $\Z_{n/2}\times\Z_2$.

\begin{corollary}\label{cor:fields}
Suppose $f$ takes the same value on all regular graphs of any given degree. Let $c$ be the least accepted regular degree.
\begin{enumerate}
\item If $n$ or $c$ is odd, then $\HH_*(\Delta;\Q)\ne0$.
\item If $4\mid n$, then $\HH_*(\Delta;\F_2)\ne0$.
\item For every prime $p$ dividing $n/\gcd(n,c)$, we have $\HH_*(\Delta;\F_p)\ne0$.
\end{enumerate}
\end{corollary}

\begin{proof}
The degrees represented in Lemma~\ref{lem:threshold} exhaust all possible regular degrees, since odd order forces even degree by the handshaking lemma. Thus the same threshold holds for every regular graph. Cyclic translations give part~(1), and~\eqref{eq:three} gives part~(2).

For part~(3), rational nonvanishing implies nonvanishing over every $\F_p$ by the boundary rank comparison in Lemma~\ref{lem:integer}. We may therefore assume that $n$ and $c$ are even. For $p=2$, the divisibility condition forces $4\mid n$, so part~(2) applies. For odd $p$, the choice $q=p^{v_p(n)}$ gives $q\nmid c$ and $n/q$ even. Apply Proposition~\ref{prop:blocks} to the circulants of order $n$.
\end{proof}

For example, at $(n,c)=(30,8)$ the quotient in part~(3) is $15$, so the conclusion holds in both characteristics $3$ and $5$. At $(30,10)$ the quotient is $3$. In that case the block sums for $q=3$ and $q=5$ are $4$ and $0$, respectively. The corollary gives sufficient conditions for nonvanishing. A question left by this argument is whether $\HH_*(\Delta;\Q)\ne0$ must also hold under the hypotheses of Theorem~\ref{th:deg} when $n$ and $c$ are both even.

\end{document}